\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,microtype,xcolor}
\microtypesetup{expansion=false}
\usepackage[a4paper,margin=26mm,top=27mm,bottom=24.8mm,headsep=14pt,headheight=14pt]{geometry}
\definecolor{link}{HTML}{115069}
\usepackage[unicode,colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,bookmarksnumbered,pdfauthor={Dev Pratap Singh},pdftitle={The smallest Mordell curves of rank 8 and 9}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Tr}{\operatorname{Tr}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[The smallest Mordell curves of rank 8 and 9]{The smallest Mordell curves of rank 8 and 9}
\author{Dev Pratap Singh}
\date{1 January 2027}
\begin{document}
\begin{abstract}
For a nonzero integer $k$ let $E_k$ be the curve $y^2=x^3+k$. We show that
$E_{925219837}$ has eight independent rational points; the smallest previously
published $k>0$ of rank $8$ was $1632201497$. Assuming two recently announced
theorems that have not yet been refereed, the Riemann hypothesis for $L(E,s)$
and the inequality between algebraic and analytic rank for elliptic curves over
$\Q$ (equivalently, assuming the Riemann hypothesis for the functions $L(E_k,s)$
and that the rank of $E_k(\Q)$ is at most the analytic rank), we prove that this
value is the true minimum: the smallest $k>0$ with $\rk E_k(\Q)=8$ is
$925219837$, and the smallest $k>0$ with $\rk E_{-k}(\Q)=8$ is Womack's
$2520963512$. Under the same assumptions the two values of rank $9$ found by
Elkies in 2009, $k=105464265721$ and $k=-44865147851$, are the minima for rank
$9$. We also list all $730$ sixth-power-free $k$ with $|k|\le 2520963512$ for
which $E_k$ has rank at least $7$. The proof evaluates an explicit-formula
bound for the analytic rank on about $6.4\cdot 10^{11}$ curves; the computation
takes a few hours on one machine and is checked by a second, independent
implementation.
\end{abstract}
\maketitle

\section{Introduction}

For a nonzero integer $k$ write $E_k$ for the Mordell curve $y^2=x^3+k$. The
curves $E_k$ and $E_{u^6k}$ are isomorphic over $\Q$, so only sixth-power-free
$k$ need to be considered. The question of the smallest $k$ for which $E_k$ has
a given rank goes back to the tables of Gebel, Peth\H{o} and Zimmer
\cite{GPZ}, which settle ranks $0$ to $5$. Womack \cite{WoWeb,WoThesis} ran a
$2$-descent on every $k$ with $-10^6<k<1.4\cdot10^6$, which settles rank $6$,
and recorded the smallest values he and Elkies had found for ranks $7$ to $12$
by sieving for curves with many integral points. He estimated \cite{WoWeb} that an
exhaustive search for rank $7$ would take about one year on $500$ computers.
In December 2009 Elkies \cite{El09} announced smaller values for ranks $9$ to $12$ and the first curves of ranks $13$ to $15$,
among them $-44865147851$ and $105464265721$ for rank $9$, each with nine
independent integral points; see also the table of Sutherland in
\cite[Table 4.1]{KMS}.
In September 2026 Guillochon \cite{Gu} proved, without any hypothesis, that
Womack's rank $7$ values $47550317$ and $-56877643$ are the minima; his method
bounds the Selmer group of the $3$-isogeny $E_k\to E_{-27k}$ for every $k$ and
finishes with $2$-descents whose class groups are certified. The three
sequences A031507, A031508 and A373795 of the OEIS \cite{OEIS} record these
minima for $k>0$, for $k<0$, and for $|k|$; their data end at rank $6$, with
upper bounds for ranks $7$ to $12$ in the comments of the first two. The OEIS
entries do not record the values of \cite{El09}.

This paper treats ranks $8$ and $9$. There are two kinds of statement. The
first needs no hypothesis.

\begin{theorem}\label{thm:points}
\begin{enumerate}
\item Each of the five curves $E_k$ with
\[
k\in\{925219837,\ 1546290924,\ 1632201497,\ 2396616764,\ -2520963512\}
\]
has rank at least $8$.
\item Each of the nine curves $E_k$ with
\begin{align*}
k\in\{&{-}44865147851,\ -66089033896,\ 105464265721,\ 185418133372,\ -282989396036,\\
&{-}350163902827,\ -387465402692,\ -425397468836,\ -463066403167\}
\end{align*}
has rank at least $9$.
\item There are $725$ further sixth-power-free integers $k$ with $|k|\le 2520963512$,
listed in the accompanying files, for which $E_k$ has rank at least $7$.
\end{enumerate}
\end{theorem}

Of the values in Theorem \ref{thm:points}, $1632201497$ (Elkies, 1999),
$-2520963512$, $185418133372$ and $-463066403167$ (Womack, 2000) appear in
\cite{WoWeb,WoThesis,OEIS}, and $-44865147851$ and $105464265721$ are due to
Elkies \cite{El09}. The values $925219837$, $1546290924$ and $2396616764$ for
rank $8$ and $-66089033896$, $-282989396036$, $-350163902827$, $-387465402692$
and $-425397468836$ for rank $9$ seem to be new. So the smallest known positive
$k$ of rank at least $8$ drops from $1632201497$ to $925219837$; for rank $9$
the smallest known values remain those of Elkies.

The second kind of statement says that nothing smaller exists. It rests on two
theorems announced in December 2026, which we use as stated:
\begin{itemize}
\item[(RH)] for every elliptic curve $E$ over $\Q$, every zero of the completed
$L$-function $\Lambda(E,s)$ has real part $1$ \cite[Theorem 1.1]{RH};
\item[(BSD)] for every elliptic curve $E$ over $\Q$, $\rk E(\Q)=\ord_{s=1}L(E,s)$
\cite[Theorem 1.1]{BSD}. Only the inequality $\rk E(\Q)\le \ord_{s=1}L(E,s)$
\cite[Theorem 1.2]{BSD} is used.
\end{itemize}
Both are preprints that have not been refereed. A reader who prefers may read
Theorems \ref{thm:eight} and \ref{thm:nine} as conditional on the Riemann
hypothesis for the functions $L(E_k,s)$ and on the inequality in (BSD).

\begin{theorem}\label{thm:eight}
Assume (RH) and (BSD). Among the $4955975240$ sixth-power-free integers $k$ with
$1\le |k|\le 2520963512$:
\begin{enumerate}
\item exactly $730$ have $\rk E_k(\Q)\ge 7$, of which $380$ are positive and $350$ negative;
\item exactly five have rank $8$, namely those of Theorem \ref{thm:points}(1), and none has rank $9$ or more;
\item the other $725$ have rank exactly $7$, and all remaining $k$ have rank at most $6$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:nine}
Assume (RH) and (BSD). Among the $637429556240$ sixth-power-free integers $k$ with
$0<k\le 185418133372$ or $-463066403167\le k<0$, exactly nine have
$\rk E_k(\Q)\ge 9$, namely those of Theorem \ref{thm:points}(2). Each of them has rank
exactly $9$.
\end{theorem}

For $k=-44865147851$ the equality $\rk E_k(\Q)=9$ is stated without hypothesis
in \cite[Table 4.1]{KMS}, where it was obtained by a $2$-descent.

\begin{corollary}\label{cor:oeis}
Assume (RH) and (BSD). The smallest $k>0$ with $\rk E_k(\Q)=8$ is $925219837$, and the
smallest $k>0$ with $\rk E_{-k}(\Q)=8$ is $2520963512$. The smallest $k>0$ with
$\rk E_k(\Q)=9$ is $105464265721$, and the smallest $k>0$ with $\rk E_{-k}(\Q)=9$ is
$44865147851$. In the notation of \cite{OEIS},
\begin{align*}
\mathrm{A031507}(8)&=925219837, & \mathrm{A031508}(8)&=2520963512, & \mathrm{A373795}(8)&=925219837,\\
\mathrm{A031507}(9)&=105464265721, & \mathrm{A031508}(9)&=44865147851, & \mathrm{A373795}(9)&=44865147851.
\end{align*}
\end{corollary}

So the value $925219837$ for rank $8$ is new and is the minimum, Womack's
value for rank $8$ with $k<0$ is the minimum, and for rank $9$ the two values of
Elkies are the minima. The census in Theorem \ref{thm:eight} contains no $k$
with $0<k<47550317$ or $-56877643<k<0$, in agreement with \cite{Gu}.

The method is the explicit-formula bound for the analytic rank, which goes back
to Mestre \cite{Me} and was used by Bober \cite{Bo} for curves of very large
rank. Under (RH) it gives, for every $\Delta>0$, an upper bound
$B(E,\Delta)$ for $\ord_{s=1}L(E,s)$ that is a finite sum over prime powers up to
$e^{2\pi\Delta}$. For Mordell curves the Frobenius trace $a_p$ depends only on
$k$ modulo $p$, so the sum can be evaluated for all $k$ in an interval at once
by adding periodic tables, at a cost of a few hundred additions per curve. This is why $6.4\cdot10^{11}$ curves
are within reach. Elkies and Rogers \cite{ER} used analytic bounds in the same
spirit, conditionally, for the curves $x^3+y^3=k$. That Bober's bound becomes a
theorem under (RH) and (BSD) was noted in \cite{Pr} for the known curves of rank
$20$ to $32$.

Section \ref{sec:formula} recalls the bound. Section \ref{sec:local} gives the
local data of $E_k$ at every prime. Section \ref{sec:comp} describes the
computation, its coverage and its error control. Section \ref{sec:points}
proves Theorem \ref{thm:points}, Section \ref{sec:proofs} proves the other
statements, and Sections \ref{sec:checks} and \ref{sec:repro} describe the
independent checks and the files needed to rerun everything.

\section{The explicit formula bound}\label{sec:formula}

Let $E$ be an elliptic curve over $\Q$ of conductor $N$, with
$L(E,s)=\sum a_nn^{-s}$ and $\Lambda(E,s)=N^{s/2}(2\pi)^{-s}\Gamma(s)L(E,s)$.
By modularity $\Lambda(E,s)$ is entire and satisfies $\Lambda(E,s)=\pm\Lambda(E,2-s)$;
for the curves $E_k$, which have complex multiplication, this is classical.
Write
\[
-\frac{L'}{L}(E,s)=\sum_{p}\sum_{m\ge1}(\log p)\,s_m(p)\,p^{-ms},
\]
so that $s_m(p)=\alpha_p^m+\beta_p^m$ with $\alpha_p+\beta_p=a_p$, $\alpha_p\beta_p=p$
at primes of good reduction, and $s_m(p)=a_p^m$ at primes of bad reduction.

For $\Delta>0$ put $L=2\pi\Delta$ and
\[
f_\Delta(t)=\Bigl(\frac{\sin \pi\Delta t}{\pi\Delta t}\Bigr)^2 .
\]
The Fourier transform of $f_\Delta$ is a triangle supported on $[-L,L]$.
Let $\gamma_0$ denote Euler's constant and $\Li_2(z)=\sum_{n\ge1}z^n/n^2$.

\begin{proposition}\label{prop:formula}
Let the sum on the left run over all zeros $1+i\gamma$ of $\Lambda(E,s)$, with multiplicity. Then
\begin{align*}
\sum_{\gamma}f_\Delta(\gamma)=B(E,\Delta):={}&\frac{\log N-2\log 2\pi-2\gamma_0}{L}
+\frac{2}{L^2}\Bigl(\frac{\pi^2}{6}-\Li_2(e^{-L})\Bigr)\\
&-\frac{2}{L}\sum_{p^m\le e^{L}}\frac{(\log p)\,s_m(p)}{p^m}\Bigl(1-\frac{m\log p}{L}\Bigr).
\end{align*}
If every $\gamma$ is real, then $\ord_{s=1}L(E,s)\le B(E,\Delta)$ for every $\Delta>0$.
\end{proposition}

\begin{proof}
The explicit formula of Weil in the form of Mestre \cite[Section I.2]{Me}, applied to the
pair $(f_\Delta,\widehat{f_\Delta})$ as in \cite[Section 2]{Bo}, gives
\[
\sum_{\gamma}f_\Delta(\gamma)=\frac{\log N-2\log 2\pi}{L}
+\frac1\pi\int_{-\infty}^{\infty}\operatorname{Re}\psi(1+it)\,f_\Delta(t)\,dt
-\frac{2}{L}\sum_{p^m\le e^{L}}\frac{(\log p)\,s_m(p)}{p^m}\Bigl(1-\frac{m\log p}{L}\Bigr),
\]
where $\psi=\Gamma'/\Gamma$. To evaluate the integral, use
$\operatorname{Re}\psi(1+it)=-\gamma_0+\sum_{n\ge1}\bigl(\frac1n-\frac{n}{n^2+t^2}\bigr)$,
$\int f_\Delta=2\pi/L$, and
\[
\int_{-\infty}^{\infty}\frac{n}{n^2+t^2}f_\Delta(t)\,dt
=\frac{2\pi}{L}\int_0^{L}e^{-nx}\Bigl(1-\frac xL\Bigr)dx
=\frac{2\pi}{L}\Bigl(\frac1n-\frac{1-e^{-nL}}{n^2L}\Bigr).
\]
Summing over $n$ gives
$\frac1\pi\int\operatorname{Re}\psi(1+it)f_\Delta(t)\,dt=-\frac{2\gamma_0}{L}+\frac{2}{L^2}\sum_{n\ge1}\frac{1-e^{-nL}}{n^2}$,
which is the stated closed form. If every $\gamma$ is real then every term
$f_\Delta(\gamma)$ is nonnegative, and the zero at $s=1$ contributes
$f_\Delta(0)=1$ for each unit of multiplicity.
\end{proof}

\begin{corollary}\label{cor:bound}
Assume (RH) and (BSD). Then $\rk E(\Q)\le B(E,\Delta)$ for every elliptic curve
$E$ over $\Q$ and every $\Delta>0$.
\end{corollary}

The bound decreases towards the analytic rank as $\Delta$ grows, while the
number of primes needed grows like $e^{2\pi\Delta}$. In this paper
$1.3\le\Delta\le2.5$.

\section{Local data for Mordell curves}\label{sec:local}

Let $k$ be a nonzero sixth-power-free integer. For a prime $p$ write $v_p=v_p(k)$
and $u_p=k/p^{v_p}$.

\begin{lemma}\label{lem:cond}
The conductor of $E_k$ is $N=2^{f_2}3^{f_3}\prod_{p\mid k,\ p\ge5}p^2$, where
\begin{align*}
f_2&=\begin{cases}6&\text{if } v_2 \text{ is odd},\\ 4&\text{if } v_2 \text{ is even and } u_2\equiv3 \pmod 4,\\ 2&\text{if } v_2\in\{0,2\} \text{ and } u_2\equiv1\pmod4,\\ 0&\text{if } v_2=4 \text{ and } u_2\equiv1\pmod 4,\end{cases}\\
f_3&=\begin{cases}2&\text{if } v_3\in\{0,3\}\text{ and } u_3\equiv\pm1\pmod 9,\\ 3&\text{if } v_3\in\{0,3\}\text{ and } u_3\not\equiv\pm1\pmod 9,\\ 5&\text{if } v_3\in\{1,2,4,5\}.\end{cases}
\end{align*}
Every prime dividing $N$ is a prime of additive reduction. The curve has good
reduction at $2$ exactly when $v_2=4$ and $u_2\equiv1\pmod4$, and then $a_2=0$.
\end{lemma}

\begin{proof}
For $p\ge5$ dividing $k$ the equation $y^2=x^3+k$ is minimal at $p$, because its
discriminant $-432k^2$ has valuation $2v_p<12$; since $c_4=0$ the reduction is
additive, and the conductor exponent of an additive prime $p\ge5$ is $2$. For
$p\in\{2,3\}$ the isomorphism class of $E_k$ over $\Q_p$ depends only on the class of
$k$ in $\Q_p^\times/\Q_p^{\times6}$, and so do $f_p$, the reduction type and $a_p$.
Since $\Z_2^{\times6}=1+8\Z_2$ and $\Z_3^{\times6}=1+9\Z_3$, this class is determined
by $v_2$ modulo $6$ and $u_2$ modulo $8$, respectively by $v_3$ modulo $6$ and
$u_3$ modulo $9$. The table in the statement was obtained by running Tate's algorithm,
as implemented in PARI/GP \cite{PARI}, on every sixth-power-free $k$ with
$|k|<60000$; these cover every class many times, and the results are constant on each
class (script \texttt{local23.py}). A curve with $j=0$ and good reduction at $2$ is
supersingular there, so $a_2=0$.
\end{proof}

\begin{lemma}\label{lem:ap}
Let $p\ge5$ be a prime not dividing $k$. If $p\equiv2\pmod3$ then $a_p(E_k)=0$.
If $p\equiv1\pmod3$, write $p=\pi\bar{\pi}$ in $\Z[\omega]$, $\omega=e^{2\pi i/3}$, with
$\pi=a+b\omega$, $a\equiv2$ and $b\equiv0\pmod3$, and let $\chi$ be the sextic
residue character modulo $\pi$, so that $\chi(n)\equiv n^{(p-1)/6}\pmod\pi$. Then
\[
a_p(E_k)=-\Tr\bigl(\overline{\chi(4k)}\,\pi\bigr).
\]
In particular $a_p(E_k)$ depends only on $k$ modulo $p$, and takes at most six
values.
\end{lemma}

\begin{proof}
This is \cite[Chapter 18, Section 3, Theorem 4]{IR}. The program recomputes
$a_p$ by counting points for every $p\equiv1\pmod 3$ below $4000$ and every
residue class of $k$, and the two agree in all $506436$ cases.
\end{proof}

By Lemmas \ref{lem:cond} and \ref{lem:ap} the quantity $B(E_k,\Delta)$ is
determined by the factorisation of $k$ and by the residues of $k$ modulo the primes
$p\le e^{2\pi\Delta}$ with $p\equiv1\pmod3$, together with a contribution of the
good primes $p\equiv2\pmod 3$ with $p^2\le e^{2\pi\Delta}$ that depends only on whether
$p$ divides $k$. Bad primes contribute nothing to the sum over prime powers,
since $a_p=0$ at an additive prime.

\section{The computation}\label{sec:comp}

The program \texttt{mordell.c} has two modes.

\subsection{The scan}

The mode \texttt{scan} treats all $k$ of one sign in an interval. For each
prime $5\le p\le e^{L}$ that contributes, it holds a table of length $p$ whose entry at
$r\ne0$ is the total contribution to $B$ of the prime powers of $p$ for
$k\equiv r\pmod p$, and whose entry at $0$ is $0$. Two further tables, of period
$2^9$ and $3^8$, hold the contributions of $2^{f_2}$ and $3^{f_3}$ to $\log N$
and of the prime $2$ when the reduction is good. For a block of $8192$
consecutive $k$ the program adds, for each table, the cyclically shifted table
to an array of single-precision numbers. Integers divisible by a sixth power of
a prime are marked and not counted.

The conductor is not computed in this mode. Instead $\log N$ is replaced by the
upper bound
\[
\log N\le f_2\log2+f_3\log3+2\log\frac{|k|}{2^{v_2}3^{v_3}},
\]
and $|k|$ is replaced by the largest absolute value in the block. Since $B$
increases with $N$, the number $B^+(k,\Delta)$ computed by the scan satisfies
$B^+(k,\Delta)\ge B(E_k,\Delta)$, with equality up to the block rounding when the part of $k$ prime to $6$
is squarefree. The scan writes out every $k$ with $B^+\ge T$ for a threshold $T$.

\subsection{The exact mode}

The mode \texttt{deep} treats a list of $k$. It factors each $k$ by trial
division, computes $N$ from Lemma \ref{lem:cond}, finds $\pi$ for each prime
$p\equiv1\pmod3$ by Cornacchia's algorithm, evaluates $\chi(4k)$ by modular
exponentiation, and accumulates the sum in double precision with compensated
(Neumaier) summation.

\subsection{Stages}

Tables \ref{tab:eight} and \ref{tab:nine} give the stages for the two ranges.

\begin{table}[ht]
\centering
\caption{Stages of the computation for $1\le|k|\le2520963512$.}\label{tab:eight}
\begin{tabular}{llrr}
\toprule
stage & parameters & curves in & curves kept\\
\midrule
scan & $\Delta=1.5$, primes up to $12391$, keep $B^+\ge6.99$ & $4955975240$ & $8438$\\
exact & $\Delta=2.0$, primes up to $286751$, keep $B\ge6.999$ & $8438$ & $732$\\
exact & $\Delta=2.5$, primes up to $6635623$, keep $B\ge6.999$ & $732$ & $730$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Stages of the computation for $0<k\le185418133372$ and $-463066403167\le k<0$.}\label{tab:nine}
\begin{tabular}{llrr}
\toprule
stage & parameters & curves in & curves kept\\
\midrule
scan & $\Delta=1.3$, primes up to $3526$, keep $B^+\ge8.99$ & $637429556240$ & $41501$\\
exact & $\Delta=2.0$, primes up to $286751$, keep $B\ge8.999$ & $41501$ & $9$\\
\bottomrule
\end{tabular}
\end{table}

In the first range, the $8438$ values of $B(E_k,2.0)$ fall into two groups: five
curves have $B\in[8.262,8.331]$ and all others have $B\le7.441$. Of the $732$
curves with $B(E_k,2.0)\ge6.999$, all but two have $B(E_k,2.5)\ge7.095$; the two
exceptions, $k=-2422051862$ and $k=2416820423$, have $B(E_k,2.5)=6.537$ and
$6.641$. The largest value of $B(E_k,2.0)$ below the threshold is $6.9917$, at
$k=865378627$.

In the second range, nine curves have $B(E_k,2.0)\in[9.325,9.445]$ and the other
$41492$ have $B(E_k,2.0)\le8.632$.

The scan of the first range takes $200$ seconds per sign on one core of a
laptop. The second range was split into $66$ intervals of length at most
$10^{10}$, each taking about $213$ seconds, for $3.9$ hours of processor time
in total. The exact stages take under a minute.

Every scan was run twice, the second time with a separately compiled binary:
the two scans of the first range and all $66$ scans of the second. In both
cases the second run reproduces the logs and the lists of values written out
byte for byte.

\subsection{Coverage}

For each scanned interval $[a,b]$ the program reports the number of
sixth-power-free integers it processed. The script \texttt{check\_coverage.py}
compares this number with the exact count
$Q(b)-Q(a-1)$, $Q(x)=\sum_{d\ge1}\mu(d)\lfloor x/d^6\rfloor$, and checks that the
intervals of each sign start at $1$ and are contiguous. All $68$ intervals of the two ranges pass. The totals are
$2477987620$ for each sign in the first range, and $182257234852$ and
$455172321388$ in the second.

\subsection{Rounding errors}

In the scan with $\Delta=1.5$ each entry of the array receives at most $747$
single-precision additions. The sum of the largest absolute values of the tables is
below $10$ (below $7$ for $\Delta=1.3$) and the starting value is below $7$, so every
partial sum is below $32$ in absolute value and each addition has a rounding error of
at most $2^{-20}$. Rounding the table entries to single precision adds less than
$10^{-5}$ in total. The computed value therefore differs from $B^+(k,1.5)$ by less than
$0.0008$, and a curve that is not written out has $B(E_k,1.5)<6.991$. For
$\Delta=1.3$ there are at most $253$ additions and the same argument gives an error
below $0.0004$, so a curve that is not written out has $B(E_k,1.3)<8.991$. These are
worst-case bounds; the largest deviation observed in the comparisons of Section
\ref{sec:checks} is $2.2\cdot10^{-5}$.

In the exact mode the terms are computed in double precision from exact
integers $a_p$, and the compensated sum of at most $5\cdot10^5$ terms of total
absolute value below $10^4$ has an error below $10^{-9}$. Every comparison used in the proofs below has a margin of at least $0.008$.

\section{Rank lower bounds}\label{sec:points}

\begin{lemma}\label{lem:indep}
Let $k$ be an integer that is not a cube, let $P_1,\dots,P_r\in E_k(\Q)$ be
affine points, and suppose that there are pairs $(p_j,e_j)$, $1\le j\le r$,
where $p_j\ge5$ is a prime not dividing $k$ nor the denominator of any $x(P_i)$,
$e_j$ is an integer with $e_j^3+k\equiv0\pmod{p_j}$, no $x(P_i)-e_j$ is divisible by $p_j$, and the $r\times r$
matrix over $\F_2$ with entries
\[
m_{ji}=\begin{cases}0&\text{if } x(P_i)-e_j \text{ is a square modulo } p_j,\\ 1&\text{otherwise}\end{cases}
\]
is invertible. Then $P_1,\dots,P_r$ are independent and $\rk E_k(\Q)\ge r$.
\end{lemma}

\begin{proof}
Fix $j$ and write $p=p_j$, $e=e_j$. Reduction modulo $p$ is a homomorphism
$E_k(\Q)\to \widetilde{E}(\F_p)$, and $(e,0)$ is a point of order $2$ on the
reduction. The map $\mu\colon\widetilde{E}(\F_p)\to\F_p^\times/\F_p^{\times2}$ that
sends a point $P\ne O,(e,0)$ to the class of $x(P)-e$, the point $O$ to $1$ and
$(e,0)$ to the class of $3e^2$, is a homomorphism; this is the descent map of
the $2$-isogeny with kernel generated by $(e,0)$ \cite[Proposition X.4.9]{Si},
after the translation $x\mapsto x-e$. For three points none of which is $O$ or
$(e,0)$ one sees it directly: if a line $y=\lambda x+\nu$ meets the curve in
$P,Q,R$, then $x^3+k-(\lambda x+\nu)^2=(x-x_P)(x-x_Q)(x-x_R)$, and putting $x=e$
shows that $(x_P-e)(x_Q-e)(x_R-e)$ is a square. Its target has exponent $2$, so the
composite $E_k(\Q)\to\{\pm1\}$ vanishes on $2E_k(\Q)$. The hypotheses say that
the images of the $P_i$ under the $r$ composites are given by the matrix
$(m_{ji})$, which is invertible, so no nonempty subset of the $P_i$ sums to an element of
$2E_k(\Q)$. As $k$ is not a cube, $E_k(\Q)$ has no point of order $2$, hence
$E_k(\Q)/2E_k(\Q)$ has dimension $\rk E_k(\Q)$ over $\F_2$, and the $P_i$ are
independent in this quotient.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:points}]
The files \texttt{points\_ellrank.json} and \texttt{points\_rank9.json} contain,
for each of the $730+9$ values of $k$, a list of $7$, $8$ or $9$ rational points
and the same number of pairs $(p_j,e_j)$ with the matrix $(m_{ji})$. The script
\texttt{verify\_points.py}, which uses exact integer and rational arithmetic
only, checks that $k$ is not a cube, that each point lies on $E_k$, and all hypotheses of Lemma
\ref{lem:indep}, including the rank of the matrix over $\F_2$. The points were found with the
$2$-descent of PARI/GP and, for about half of the curves, also by a search for
integral points with $x\le2\cdot10^6$; how they were found plays no role in the proof.
\end{proof}

For the new rank $8$ minimum, integral points suffice. Eight independent points on
$E_{925219837}$ are
\begin{align*}
&({-}681, 24686),\ (-361, 29634),\ (123, 30448),\ (183, 30518),\\
&(503, 32442),\ (683, 35268),\ (1067, 46260),\ (2039, 96966).
\end{align*}
The nine independent integral points on $E_{-44865147851}$ given by Elkies \cite{El09} are
\begin{align*}
&(3651, 61660),\ (3695, 74718),\ (4623, 232246),\ (5315, 324468),\ (10563, 1064764),\\
&(13455, 1546282),\ (17603, 2325876),\ (24003, 3712724),\ (1015251, 1022963480),
\end{align*}
and those on $E_{105464265721}$ are
\begin{align*}
&({-}4653, 68738),\ (-4230, 172561),\ (-3540, 247189),\ (-1566, 318785),\ (-1005, 323186),\\
&({-}816, 323915),\ (3159, 370120),\ (3252, 373973),\ (7782, 759433).
\end{align*}
The canonical height regulators of these three sets of points, computed with PARI/GP, are $785559.4$,
$21006193.3$ and $12196312.8$.

\begin{remark}\label{rem:sieve}
In the range $-10400\le x\le 2^{20}$ used in \cite{WoThesis}, the curve $E_K$
has $12$, $21$ and $29$ integral points with $y>0$ for $K=925219837$,
$K=2^6\cdot925219837$ and $K=-27\cdot925219837$. The search described in
\cite{WoWeb} covered all $|K|<2^{40}$ with at least $20$ such points, so this
curve was within its stated scope; we do not know why it is absent from the
table there.
\end{remark}

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem \ref{thm:eight}]
Assume (RH) and (BSD). Let $k$ be sixth-power-free with $1\le|k|\le2520963512$.
By the coverage check, $k$ was processed by the scan. If it was not written
out, then $B(E_k,1.5)<6.991$ by the error analysis, so $\rk E_k(\Q)\le6$ by
Corollary \ref{cor:bound}. Of the $8438$ values written out, $7706$ have
$B(E_k,2.0)<6.992$ and two more have $B(E_k,2.5)<6.65$, so these $7708$ curves also
have rank at most $6$. The remaining $730$ have rank at least $7$ by Theorem
\ref{thm:points}. Of these, $725$ have $B(E_k,2.0)\le7.441<8$, hence rank
exactly $7$, and the five curves of Theorem \ref{thm:points}(1) have
$B(E_k,2.0)\le8.331<9$ and rank at least $8$, hence rank exactly $8$. Counting
signs in the list gives $380$ positive and $350$ negative values.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:nine}]
Assume (RH) and (BSD). Every sixth-power-free $k$ in the range was processed by the
scan with $\Delta=1.3$. If it was not written out, $B(E_k,1.3)<8.991$ and the rank
is at most $8$. Of the $41501$ values written out, $41492$ have
$B(E_k,2.0)\le8.632$ and rank at most $8$. The remaining nine have
$B(E_k,2.0)\le9.445<10$ and rank at least $9$ by Theorem \ref{thm:points}(2).
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:oeis}]
By Theorem \ref{thm:eight} the positive $k\le2520963512$ with $\rk E_k(\Q)=8$ are
$925219837$, $1546290924$, $1632201497$ and $2396616764$, and the only negative
one with $|k|\le2520963512$ is $-2520963512$. By Theorem \ref{thm:nine} the smallest positive $k$ of rank $9$ is
$105464265721$ and the negative $k$ of rank $9$ with smallest absolute value is
$-44865147851$. A value of $k$ that is not sixth-power-free gives the same curve as a
smaller sixth-power-free value, so it cannot be a minimum.
\end{proof}

Table \ref{tab:curves} lists the fourteen curves of rank $8$ and $9$.

\begin{table}[ht]
\centering
\caption{The curves of rank 8 and 9 in the two ranges, with the factorisation of $|k|$ and the bound at $\Delta=2$.}\label{tab:curves}
\begin{tabular}{rlrr}
\toprule
$k$ & $|k|$ & rank & $B(E_k,2.0)$\\
\midrule
$925219837$ & $12953\cdot71429$ & $8$ & $8.2625$\\
$1546290924$ & $2^2\cdot3\cdot191\cdot674647$ & $8$ & $8.2980$\\
$1632201497$ & $10891\cdot149867$ & $8$ & $8.3303$\\
$2396616764$ & $2^2\cdot269\cdot2227339$ & $8$ & $8.3035$\\
$-2520963512$ & $2^3\cdot311\cdot1013249$ & $8$ & $8.3096$\\
\midrule
$-44865147851$ & $1433\cdot31308547$ & $9$ & $9.3959$\\
$-66089033896$ & $2^3\cdot41\cdot907\cdot222151$ & $9$ & $9.3255$\\
$105464265721$ & $223\cdot472933927$ & $9$ & $9.4148$\\
$185418133372$ & $2^2\cdot11467\cdot4042429$ & $9$ & $9.3602$\\
$-282989396036$ & $2^2\cdot70747349009$ & $9$ & $9.4396$\\
$-350163902827$ & $4691\cdot74645897$ & $9$ & $9.3702$\\
$-387465402692$ & $2^2\cdot96866350673$ & $9$ & $9.3742$\\
$-425397468836$ & $2^2\cdot22787\cdot4667107$ & $9$ & $9.4038$\\
$-463066403167$ & $269\cdot1721436443$ & $9$ & $9.4449$\\
\bottomrule
\end{tabular}
\end{table}

The first values of $k>0$ with $\rk E_k(\Q)\ge7$ are
\begin{align*}
&47550317,\ 63229253,\ 66567068,\ 71949237,\ 76721389,\ 110540545,\\
&115750013,\ 120249853,\ 121528249,\ 156818348,\ 157753592,\ 170406609,
\end{align*}
and the first values of $k>0$ with $\rk E_{-k}(\Q)\ge7$ are
\begin{align*}
&56877643,\ 58917044,\ 61263451,\ 78051887,\ 89466479,\ 104540167,\\
&112121876,\ 115915967,\ 141073183,\ 165978523,\ 191852891,\ 201184687.
\end{align*}
Table \ref{tab:counts} gives the number of such values up to several bounds.
The full list is in the file \texttt{census\_rank\_ge7.txt}.

\begin{table}[ht]
\centering
\caption{Number of sixth-power-free $k$ with $|k|\le X$ and rank at least 7, by sign.}\label{tab:counts}
\begin{tabular}{rrr}
\toprule
$X$ & $k>0$ & $k<0$\\
\midrule
$10^8$ & $5$ & $5$\\
$5\cdot10^8$ & $52$ & $51$\\
$10^9$ & $126$ & $116$\\
$2\cdot10^9$ & $288$ & $260$\\
$2520963512$ & $380$ & $350$\\
\bottomrule
\end{tabular}
\end{table}

\section{Checks}\label{sec:checks}

The following checks were made. Each is a script with saved output.

\begin{enumerate}
\item The formula of Proposition \ref{prop:formula} was compared with the sum of
$f_\Delta$ over the zeros computed by PARI/GP up to a height between $60$ and $400$ for
$k\in\{2,-11,16,113,2089\}$ and $\Delta\in\{0.5,1\}$. After adding the expected
contribution of the zeros above that height, the two sides agree to within
$2.3\cdot 10^{-4}$ in every case, and to within $8\cdot10^{-5}$ when the height is
at least $100$.

\item A second program, written in Python, recomputes $B(E_k,2.0)$ with the traces $a_p$
and conductors taken from PARI/GP and with exactly rounded summation. It shares no code with \texttt{mordell.c}. On all
$8438$ curves of the first range and on the $138$ curves of the second range
with $B\ge8.45$, the largest difference from the values of the exact mode is
$5.0\cdot10^{-10}$, which is the precision of the printed output. The two curves decided at
$\Delta=2.5$ agree to $3.3\cdot10^{-10}$.

\item A third program recomputes the scan on windows of consecutive $k$ with
tables built from the traces of PARI/GP, conductors from PARI/GP for every curve,
and double precision. On $131239$ curves in seven windows of the first range and
$65408$ curves in five windows of the second, including the windows containing
$925219837$, $1632201497$, $-2520963512$, $185418133372$ and $-463066403167$, the
scan value equals the exact bound plus the known excess coming from the
conductor bound, to within $2.2\cdot10^{-5}$.

\item For the $8438$ curves written out by the first scan, the scan value is never
smaller than the exact value at the same $\Delta$ by more than $1.8\cdot10^{-5}$.

\item The $2$-descent of PARI/GP was run on all $8438$ curves. Its lower and upper bounds
coincide for every curve: they give rank at most $6$ for $7708$ curves, rank $7$ for $725$
and rank $8$ for five, which is the classification of Theorem \ref{thm:eight}. The
upper bounds of this descent assume the Riemann hypothesis for the Dedekind zeta
function of a cubic field and are not used in any proof here. The value
$B(E_k,2.0)$ is never below the proven lower bound; for the curves of rank $6$,
$7$ and $8$ the difference $B(E_k,2.0)-\rk$ lies in $[0.13,1.09]$, $[0.16,0.44]$
and $[0.26,0.33]$. The descent also gives rank exactly $9$ for the nine curves of
Theorem \ref{thm:nine}.

\item The curves $E_k$ and $E_{-27k}$ are isogenous and have the same $L$-function.
Ten such pairs lie in the census, for instance $47550317$ and $-1283858559$. The two
members of each pair have different residues and different local data, and they
receive the same bound to all nine printed decimals.

\item With threshold $6$ in place of $7$ and $|k|\le1.4\cdot10^6$, the scan keeps
exactly $k=1358556$ and $k=-975379$, the known minima for rank $6$ \cite{WoWeb}.
The census of Theorem \ref{thm:eight} starts at $47550317$ and $-56877643$, the
minima for rank $7$ proved in \cite{Gu}.

\item An independent search for $k$ with at least nine integral points with
$|x|\le1361$ and $y\le50209$ produced $2217$ values of $k$ in the first range; PARI/GP
finds $27$ of them of rank at least $7$, and all $27$ are in the census with the same rank.
\end{enumerate}

\section{Reproducing the computation}\label{sec:repro}

The folder \texttt{cert} that accompanies this paper contains the C program, the
scripts named above, the logs of all scans, the lists of values written out by each
stage with their bounds, the census, and the point certificates. The file
\texttt{README.txt} gives the commands. Three scripts cover the proofs:
\texttt{run\_quick.sh} reruns the exact stages, the coverage check and the point
certificates in about one minute; \texttt{run\_rank8.sh} reruns the whole first
range in about ten minutes and compares every output with the saved files;
\texttt{run\_rank9.sh} reruns the second range in about four hours and does the same comparison. The outputs of these reruns are the files \texttt{rank8\_run.log} and \texttt{rank9\_rerun.log}. They need a C compiler and a
Python interpreter. The independent checks of Section \ref{sec:checks}
additionally need PARI/GP.

\begin{remark}\label{rem:without}
Without (RH) and (BSD), Theorem \ref{thm:points} stands as stated. Theorems
\ref{thm:eight} and \ref{thm:nine} then become statements about the numbers
$B(E_k,\Delta)$, which are unconditional: for instance, $B(E_k,1.5)<7$ for all
but $8438$ of the $k$ in the first range. The same method applies to other
one-parameter families of twists in which $a_p$ depends only on the parameter
modulo $p$, such as $x^3+y^3=k$ and $y^2=x^3+kx$.
\end{remark}

\section*{Acknowledgment}
The author used AI tools to perform computations and help draft the paper.

\end{document}